\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=24mm,headheight=22pt,headsep=6mm]{geometry}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{172F44}
\definecolor{sea}{HTML}{006867}
\definecolor{slate}{HTML}{526778}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Axel Hu (sponsor)},pdftitle={The quadratic one-sided bound for arbitrary invariant subspace families}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate!35}\leaders\hrule height .4pt\hfill}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.55em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[\,]
\titlespacing*{\section}{0pt}{2.6ex plus .8ex minus .6ex}{1.25ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .5ex minus .35ex}{1ex}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-9mm}\color{ink}\bfseries The quadratic one-sided bound for\\ arbitrary invariant subspace families}
\author{\normalsize Sponsored by Axel Hu\thanks{Axel Hu directed this project. Dot and OpenAI Codex were used extensively for the mathematics, exposition and verification. The final section describes the scope of the Lean proofs.}}
\date{\small December 2026}
\begin{document}
\maketitle\vspace{-5mm}
\begin{abstract}
Let a group act linearly on a vector space over any field and
permute a nonempty family of subspaces. Write $d(A,B)=\dim(A/(A\cap B))$.
If $d(A,B)\le k$ for every ordered pair of members, we construct
a single invariant subspace $H$ such that $d(H,A)\le k$ and
$d(A,H)\le k^2$ for every member $A$.
This improves the general $k,k(k+1)$ bound of Polishchuk and Ryan
for vector spaces. The family, the group and the ambient dimension
may be infinite. A finite set of tests of size bounded in terms of $k$
determines all optimal laws of a two-stage minimax problem and yields
a canonical choice for each fixed slope. For irreducible actions and $k\ge2$
we determine the two possible finite dimensions at sharpness,
derive a projective-plane obstruction, and give a sharp example
with two different ranks. The main existence theorem has an
end-to-end Lean proof.
\end{abstract}

\section{The asymmetric approximation problem}
For subspaces $A,B$ put $d(A,B)=\dim(A/(A\cap B))$.
It measures how many independent directions in $A$ are missing
from $B$. If one insists that an invariant approximant lose at most
$k$ directions against every member of a family, what loss is
necessary in the opposite direction?

\begin{theorem}[Arbitrary invariant families]\label{generalMultiOrbit}
Let \(G\) act by linear automorphisms on a vector space \(V\) over an
arbitrary field \(K\), and let \(\mathcal F\) be a nonempty invariant family
of subspaces. Fix an integer \(k\ge0\) and suppose
\[
 d(A,B)=\dim_K(A/(A\cap B))\leq k
 \qquad(A,B\in\mathcal F).
\]
Then there exists
a \(G\)-invariant subspace \(H\) with
\[
 d(H,A)\leq k,\qquad d(A,H)\leq k^2\quad(A\in\mathcal F).
\]
The ambient space, group, and family may all be infinite, and reducibility and
mixed relative heights are allowed.

\end{theorem}

Kazhdan and Polishchuk \cite{KP} established an invariant approximation
theorem and asked for polynomial bounds. Polishchuk and Ryan
\cite[Theorems 5.2 and 6.1]{PR} obtained the bounds $k,k(k+1)$
in a modular lattice and exhibited projective-plane examples
forcing a reverse bound of at least $k^2$ in vector spaces.
Our upper bound meets that obstruction for every prime power $k$.
We work in the subspace lattice and impose no finite-expression requirement on $H$.

The argument has two parts. First we find a finite probability
distribution of tests for which every optimal approximating space
has directed losses at most $k+1$ and $k^2$. A secondary objective
orders the relevant approximants by inclusion. The remaining unit
of loss would force an intersecting family of annihilators to carry
more fractional weight than its rank permits. Section~\ref{pack}
establishes the packing estimate and its equality case.
Section~\ref{game} proves the theorem, with an explicit finite witness
in Section~\ref{finite}. Sections~\ref{irred} and~\ref{quotients}
treat irreducible actions and explicit witnesses in reducible ones.

\section{Fractional packing and its equality case}\label{pack}
Let $U_1,\ldots,U_n$ be $r$-dimensional subspaces of a finite-dimensional
space $W$, with $r\ge1$. A fractional packing assigns real weights
$x_i\ge0$ subject to
\begin{equation}\label{test}
 \sum_i x_i\dim(U_i\cap J)\le\dim J\qquad(J\le W).
\end{equation}
All subspaces are tests. The relaxation is studied in \cite{H}.
For coordinate spaces the intersection estimate below is related
to the hypergraph bound of F\"uredi \cite{Fu}. The tight-chain
argument is related to the rank arguments in \cite{LSV,CZ}.
We include the details needed for arbitrary subspaces.

\begin{lemma}[Intersecting subspaces]\label{packing}
Suppose $\dim(U_i\cap U_j)\ge t$ for $i\ne j$, where $1\le t\le r$.
Every fractional packing has mass
\[
 X=\sum_i x_i\le \frac{r-1}{t}+\frac1r.
\]
If $t=1$ and $r\ge3$, put $v=r^2-r+1$. If
$X>r(v-1)/(v+r-2)$, a subfamily of $v$ members consists of the
line spaces of a projective plane of order $r-1$ in independent
coordinates. More precisely, there are $v$ independent one-dimensional
subspaces such that each of the selected members is the sum of the
$r$ points on its corresponding line.
\end{lemma}
\begin{proof}
There are finitely many pairs $(a(J),\dim J)$, where
$a(J)_i=\dim(U_i\cap J)$. Each variable is at most one by testing
$U_i$. Maximize the mass at a vertex of this compact polytope.
Retain only the $m$ positive coordinates and write $X$ for the new mass.
We can assume $m>0$. The rows of the tight subspaces span
$\mathbb R^m$, since otherwise a sufficiently small perturbation in
both directions in their common kernel preserves all inequalities.

The functions $a_i$ are supermodular by the inclusion
$(U_i\cap A)+(U_i\cap B)\subseteq U_i\cap(A+B)$.
If $A,B$ are tight, multiplying by the positive weights and using
modularity of dimension forces $A\cap B,A+B$ to be tight and
\[
 a(A)+a(B)=a(A\cap B)+a(A+B).
\]
Choose a saturated chain $0=J_0<\cdots<J_l$ of tight spaces ending at
one of maximum dimension. This last space contains every tight space
by closure under sums. The vectors $w_j=a(J_j)-a(J_{j-1})$ span
all tight rows. Indeed for a tight $B$, the tight space
$(B\cap J_j)+J_{j-1}$ is either $J_{j-1}$ or $J_j$.
The displayed identity makes the increment of $a(B\cap J_j)$
either zero or $w_j$. Telescoping proves the assertion. Thus
\[
 m\le l\le \dim J_l=\sum_i x_i a(J_l)_i\le rX.
\]
Testing each $U_i$ gives $tX+(r-t)x_i\le r$. Summing these $m$
inequalities gives $X\le mr/(mt+r-t)$, and $m\le rX$ gives the
claimed bound.

Suppose now that $t=1$ and the strict mass hypothesis holds.
As $mr/(m+r-1)$ increases with $m$, we have $m\ge v$. But
$m\le rX\le v$. Thus $m=l=\dim J_l=v$, $X=v/r$, and all the
single-member inequalities are equalities. In particular $x_i=1/r$,
every $U_i$ is tight and each two distinct members meet in a line.
All are contained in $J_l$. The increments $w_j$ are zero-one rows
with $r$ ones each. Each column has $r$ ones as well.
For a fixed pair of columns, their common line has a first step
$j$ at which it enters the flag, so both columns have a one there.
For each column, the overlaps with all other columns total
$r(r-1)=v-1$. Each pair therefore overlaps in exactly one row.

For each row $j$, intersect any two members having a one in that
row. Their line $L_j$ is tight and enters the flag at $j$.
Testing $L_j$ shows that exactly $r$ members contain it. They
must be precisely the $r$ columns of that row. The lines $L_j$
are independent because they enter at distinct steps. Dimension
now gives $U_i=\sum_{j:(w_j)_i=1}L_j$. The incidence matrix $P$
satisfies $P^{\mathsf T}P=(r-1)I+\mathbf 1\mathbf 1^{\mathsf T}$.
It is invertible over the reals and commutes with the all-ones
matrix by regularity, so $PP^{\mathsf T}$ has the same form.
These are the point and line incidences of the asserted plane.
\end{proof}

\section{An invariant choice from finite games}\label{game}
We prove Theorem~\ref{generalMultiOrbit}. Two subspaces are
commensurable if both directed distances are finite. The triangle
inequality $d(A,C)\le d(A,B)+d(B,C)$ follows by first passing to
$A\cap B$, then to $A\cap B\cap C$. In particular commensurability
is transitive. Any finite collection in one class has its intersection
of finite codimension in its sum, by intersecting the finitely many
finite-codimension restrictions inside each member. This justifies
all the finite quotient computations below.

\subsection{Directional estimates}
Assume $k\ge1$ and fix a slope
\begin{equation}\label{window}
 \frac{k}{k^2+1}<\lambda<\frac{k+1}{k^2+k+1}.
\end{equation}
The cross products differ by one. Define
$f_B(X)=\lambda d(B,X)+(1-\lambda)d(X,B)$.
The next estimate refines the comparison with sums and intersections
of \cite[Lemma 5.1]{PR}. Suppose $X$ minimizes
$\sum_i p_i f_{B_i}$ in its class for a finite probability law
on subspaces $B_i$ in that class.
\begin{lemma}[Directional rounding]\label{first}
If $A$ satisfies $d(A,B_i)\le m$ and $d(B_i,A)\le n$ on the support,
where $0\le m,n\le k$ are integers, then
\[
 \lambda d(A,X)\le m,\quad (1-\lambda)d(X,A)\le n,\qquad
 d(A,X)\le km,\quad d(X,A)\le n+1 .
\]
\end{lemma}
\begin{proof}
In a common finite quotient the loss is
$\lambda\dim B_i+(1-\lambda)\dim X-\dim(B_i\cap X)$.
Replacing $X$ by $X+A$ changes the intersection dimension by
at least $d(A,X)-d(A,B_i)$, since the image of $A\cap B_i$ in
$(X+A)/X$ has at least this dimension. Replacing $X$ by $X\cap A$
decreases the intersection dimension by at most $d(B_i,A)$.
Nonnegativity of both average loss changes gives the first two bounds.
For the other two, use
\[
 \lambda(km+1)-m=\lambda(k^2+1)-k+(k-m)(1-k\lambda)>0,
 \qquad (n+2)\lambda\le(k+2)\lambda<2
\]
by \eqref{window}, and integrality.
\end{proof}

\subsection{The lowest stratum and its finite games}
\begin{proof}[Proof of Theorem~\ref{generalMultiOrbit}]
When $k=0$ all members coincide, so suppose $k\ge1$.
Fix $\lambda$ as in \eqref{window}. On the commensurability
class of $A_0\in\mathcal F$ write
\[
 h(X)=d(X,A_0)-d(A_0,X),\quad
 f_B(X)=\lambda d(B,X)+(1-\lambda)d(X,B).
\]
Every finite tuple admits a common finite-dimensional quotient by its
intersection within its sum. Ordinary dimension identities give
\[
 \begin{split}
 h(X)-h(Y)&=d(X,Y)-d(Y,X),\\
 h(X\cap Y)+h(X+Y)&=h(X)+h(Y),\\
 X\subsetneq Y&\ \Longrightarrow\ h(X)<h(Y),\\
 f_B(X\cap Y)+f_B(X+Y)&\leq f_B(X)+f_B(Y).
 \end{split}
\]
For the last inequality, in a common finite quotient the loss is a modular
term minus \(\dim(B\cap X)\), which is supermodular. No difference of infinite
cardinal dimensions is used. The relative-height formula and distance
invariance give \(h(gX)-h(X)=h(gA_0)\). Iterating,
\(h(g^n A_0)=n h(gA_0)\), which is bounded in absolute value by \(k\). Hence
\(h(gX)=h(X)\). The lowest-height stratum \(\mathcal F_0\) is nonempty and
invariant (the heights are bounded integers). Reanchor within it. Members
of \(\mathcal F_0\) have equal relative heights, and for
\(B\in\mathcal F_0,A\notin\mathcal F_0\) we have
\(d(B,A)<d(A,B)\leq k\).

\smallskip
\emph{Finite games.}
For each finite \(E\subseteq\mathcal F_0\) containing \(A_0\), play a zero-sum
game with maximizing player \(B\in E\), minimizing player \(X\) in the
commensurability lattice, and payoff \(f_B(X)\). Call the minimizing law primal and the maximizing law dual.
We consider finitely supported probability laws. There is a uniform elementary reduction to finitely many profiles, even
when the original commensurability lattice is infinite. Choose an integer
\(R>\lambda^{-1}k+(1-\lambda)^{-1}k+k\).
If either \(d(X,A_0)>R\) or \(d(A_0,X)>R\), the triangle inequalities
and the bounds between \(A_0\) and every \(B\in E\) imply, respectively,
\[
 (1-\lambda)d(X,B)>k
 \quad\text{or}\quad
 \lambda d(B,X)>k.
\]
Thus such an \(X\) is strictly dominated by the anchor \(A_0\),
whose loss against each \(B\) is at most \(k\). For the remaining candidates,
both distances to every \(B\in E\) are bounded by \(R+k\), so their
payoff profiles on the finite set \(E\) take only finitely many values.
Choose one actual subspace representative for each of these profiles.
The finite matrix minimax theorem (for instance \cite{Sion} applied to the two simplices) yields a value \(\alpha_E\),
a maximizing law \(\mu_E\) on \(E\), and a finitely supported
minimizing law \(\nu_E\), with
\[
 \mathbb E_{\mu_E} f_B(X)\geq\alpha_E\quad\text{for every }X,
 \qquad
 \mathbb E_{\nu_E} f_B(X)\leq\alpha_E\quad(B\in E).
\]
Anchor dominance extends the first bound from the profile
representatives to the full commensurability lattice.
For \emph{every} optimal minimizing law each positive support member
\(X\) minimizes the \(\mu_E\)-loss exactly, with value \(\alpha_E\). To see this,
average these two inequalities and use positivity.

Apply Lemma~\ref{first} to the exact minimizer \(X\)
and any \(B\in E\). We obtain
\[
 \lambda d(B,X)\leq k,\quad (1-\lambda)d(X,B)\leq k,
 \qquad d(B,X)\leq k^2,\quad d(X,B)\leq k+1.
\]
In particular
\(-k^2\le h(X)\le k+1\) since \(A_0\in E\).

\smallskip
\emph{A strict secondary objective.}
Among optimal minimizing probability laws maximize
\[
 P(\nu)=\mathbb E_{\nu} h(X)^2.
\]
The maximum \(\beta_E\) exists. By the last uniform distance bounds, all
positive support members of any optimal law have joint payoff-and-height
profiles in a fixed finite alphabet. Choose one actual representative of
each such profile.
The feasible probability vectors are a nonempty compact polytope and
\(P\) is linear. This accounts for all optimal laws, not merely the initial
chosen representatives. If positive support spaces \(U,W\) were incomparable,
move a common positive amount \(\varepsilon\) of probability from \(U,W\)
to \(U\cap W,U+W\). Every expected payoff weakly decreases by
submodularity. Putting \(a=h(U)\le b=h(W)\), strict modularity gives
\(h(U\cap W)=a-\delta\), \(h(U+W)=b+\delta\) for \(\delta>0\).
Then the gain in potential is
\[
 \varepsilon\bigl(2\delta(b-a)+2\delta^2\bigr)>0,
\]
a contradiction. Thus every two-stage optimal primal law has chain support. Moreover the
union of the positive supports of \emph{all} laws attaining \(\beta_E\) is
a chain. Indeed, average any two laws, preserving feasibility and maximal potential,
and apply the same argument. Such a chain \(L_E\) has at most
\(k^2+k+2\) members by strict height.

\smallskip
\emph{Finite-profile stabilization.}
The pairs \((\alpha_E,\beta_E)\) belong to a finite set independent of
\(E\). Here is an exact coding argument which also avoids having to
compute any LP optimal value. Take the support of a two-stage optimal primal law for \(E\).
Label its positive support spaces by their distinct heights in
\(\{-k^2,\ldots,k+1\}\), and record the set of occupied height slots.
For every \(B\in E\), record its payoff row on these slots, filling unused
slots with a fixed default. Every occupied payoff belongs to the finite alphabet
\[
 \{\lambda b+(1-\lambda)a:0\le a\le k+1,\ 0\le b\le k^2, a,b\in\mathbb Z\}.
\]
The set of occupied slots and the set of row vectors form a code with only
finitely many possible values, independently of the number of tests.

If two finite games \(E,F\) have the same code, transfer the primal
law of \(F\) to the chain of \(E\) by matching occupied heights.
Every row of \(E\) has a matching row of \(F\). The transferred law
therefore obeys every \(E\) payoff bound at value \(\alpha_F\), and preserves
the secondary potential exactly. Transfer in both directions. Weak
duality gives \(\alpha_E=\alpha_F\), and secondary optimality then gives
\(\beta_E=\beta_F\). In particular both values range over finite sets.

\emph{Bounded finite witness.}
The bounded-witness argument in Section~\ref{finite}
uses only the finite games, first-order estimates, strict chain property
and finite-profile transfer just proved. It supplies one finite
\(E_*\subseteq\mathcal F_0\) and a two-stage optimal finite game on
\(E_*\) such that every two-stage optimal minimizing law for
\(E_*\) is feasible for all rows in \(\mathcal F_0\).
Its dual law \(\mu\) gives the universal lower bound \(\alpha\).
Take any of its two-stage optimal primal laws \(\nu\).
The first-stage value \(\alpha\), secondary value \(\beta\), and
the entire two-stage optimal law set agree for the finite game and the
full family. All positive supports therefore belong to the same finite
chain \(L=L_{E_*}\). In particular both laws have finite support.

\smallskip
\emph{Actual invariance.}
For every \(g\in G\), the translate \(g\nu\) obeys all the
\(\mathcal F_0\) payoff upper bounds, and \(P(g\nu)=\beta\) by height
invariance. Thus all its positive support members lie in \(L\).
If \(X\) has positive \(\nu\)-weight, both \(X,gX\) belong to this
chain and have equal height, so \(X=gX\).
Take \(H\) to be the least positive support member of \(\nu\).

\smallskip
\emph{The fractional contradiction.}
Each positive support \(X\) of \(\nu\) is an exact minimizer of the
\(\mu\)-loss with value \(\alpha\). The directed first-order inequalities
against every \(A\in\mathcal F\) therefore give
\(d(A,X)\leq k^2\), \(d(X,A)\leq k+1\).
For \(A\notin\mathcal F_0\), the strict cross gap \(d(B,A)\leq k-1\) on the
support of \(\mu\) improves the latter bound to \(k\) by Lemma~\ref{first}.

Suppose instead that \(A\in\mathcal F_0\) and \(d(H,A)=k+1\).
Since \(H\) is least in the positive support chain, all its members satisfy
\(d(X,A)=k+1\) by monotonicity and the first-order upper bound.
For \(B\in\mathcal F_0\), equal height gives
\[
 f_A(X)-f_B(X)=d(X,A)-d(X,B)\geq0.
\]
If \(\mu(B)>0\) and \(d(H,B)<k+1\), the difference is strictly positive
at \(H\), which has positive \(\nu\)-weight. Averaging first over \(\nu\)
and then over \(\mu\) would give a strict gap, whereas the
\(\mu\)-averaged expectation is \(\alpha\) and the expectation of
\(f_A\) is at most \(\alpha\). Consequently all positive
\(\mu\)-support members have \(d(H,B)=k+1\).

The last step takes place in a finite quotient of $H$. Index the support
of $\mu$ by $B_i$, write $\mu_i=\mu(B_i)$ and put
\[
 K_i=H\cap B_i,\qquad K_*=\bigcap_i K_i,\qquad
 W=H/K_*,\qquad U_i=(K_i/K_*)^\perp\le W^* .
\]
Here the perpendicular denotes the algebraic annihilator. The finite
number of $K_i$ and their codimensions $k+1$ make $W$ finite-dimensional.
Each $U_i$ has rank $k+1$. Since
$d(K_i,K_j)\le d(B_i,B_j)\le k$, the sum $(K_i+K_j)/K_*$
has codimension at least one in $W$, hence
$\dim(U_i\cap U_j)\ge1$.

For any test $J\le W^*$ let $T\le H$ be the inverse image of its
annihilator in $W$. Then $d(H,T)=\dim J$ and restriction of the
functionals in $J$ to $K_i/K_*$ has rank
$\dim J-\dim(J\cap U_i)=d(K_i,K_i\cap T)$.
The loss change in passing from $H$ to $T$ is therefore
\[
 f_{B_i}(T)-f_{B_i}(H)=
 -(1-\lambda)\dim J+\dim J-\dim(J\cap U_i).
\]
Since $H$ minimizes the $\mu$-average loss, this gives, for every $J$,
\[
 \sum_i\frac{\mu_i}{\lambda}\dim(J\cap U_i)\le\dim J .
\]
These are exactly the tests \eqref{test}. Lemma~\ref{packing} with
$r=k+1$ and $t=1$ now gives
\[
 \frac1\lambda=\sum_i\frac{\mu_i}{\lambda}\le k+\frac1{k+1}.
\]
This contradicts the strict upper endpoint of \eqref{window}.
Thus $d(H,A)\le k$ also on the lowest stratum.
\end{proof}

\section{A bounded witness and a canonical choice}\label{finite}
The argument giving a finite witness only uses the finite games of
Section~\ref{game}. In particular, the proof of stabilization below is
independent of the last step of Theorem~\ref{generalMultiOrbit}.
We write $\mathcal F_0$ for the test family and require every finite
test set to contain the anchor $A_0$. Use the same slope and the
relative height based at $A_0$. Put
\[
\begin{aligned}
 N&=k^2+k+2, & R&=(k^2+1)(k+2),\\
 M&=\bigl((k^2+k+1)(2k+2)\bigr)^N, & C&=2^N\,2^{R^N}.
\end{aligned}
\]
\begin{theorem}[Bounded witness and stabilization]
For \(k\geq1\), let \(\mathcal F_0\) be any nonempty commensurable test family satisfying the ordered distance bound \(k\), with anchor \(A_0\in\mathcal F_0\) and slope \(\lambda\) in the strict window above. There is a finite subfamily \(E_*\subseteq\mathcal F_0\) containing \(A_0\), of cardinality at most \(1+CM\), such that the full test family \(\mathcal F_0\)
and every intermediate finite subfamily of \(\mathcal F_0\) containing \(E_*\) have
\emph{exactly the same set of two-stage optimal finitely supported laws}.
In particular their two optimal values and their entire union of positive
primal supports are identical. If the test family is the lowest-height stratum of an invariant family, as above, taking the least member of this support chain gives an invariant witness for the original asymmetric bounds, canonical for the fixed \(\lambda\), and eventually constant along any increasing exhaustion.
\end{theorem}

\begin{proof}
For any finite \(E\ni A_0\), write \(L_E\) for the union of the positive
supports of the minimizing laws attaining both \(\alpha_E\) and
\(\beta_E\). The uncrossing argument makes \(L_E\) a chain of
length at most \(N\). Every \(X\in L_E\), not just a member of one
chosen optimal support, satisfies the first-order estimates
\[
 d(A_0,X)\leq k^2,\qquad d(X,A_0)\leq k+1.
\]
The triangle inequalities give for every external test \(B\in\mathcal F_0\)
\[
 d(B,X)\leq k^2+k,\qquad d(X,B)\leq 2k+1.
\]
Thus the external payoff rows on \(L_E\) take at most \(M\) possible
values. Choose a representative test of each attained row and
adjoin these representatives to \(E\), forming \(F\). If
\((\alpha_F,\beta_F)=(\alpha_E,\beta_E)\), each two-stage optimal law
for \(F\) is also two-stage optimal for \(E\), and therefore supported
on \(L_E\). Its row constraints on the representatives imply every
original constraint on the full family.

Conversely, from this feasible law and the finite dual law for \(F\),
weak duality shows that all further extensions have the same first-stage
value. Since their minimizing-law feasible sets at that value are nested,
their maximum secondary value is at most that of \(F\), and the globally
feasible law attaining \(\beta_F\) gives the reverse inequality.
Every further two-stage optimal law is also two-stage optimal for \(F\),
hence is feasible for the entire family. The converse is immediate from
the equal values. This proves equality of the full two-stage optimal
law sets, not merely equality of one optimal choice.

It remains to bound the number of enlargements. If the two values have not
stabilized on \(E\subset F\), either \(\alpha\) strictly increases, or
\(\alpha\) is unchanged and \(\beta\) strictly decreases. The explicit
finite-code transfer argument in Section~\ref{game} bounds the number
of possible attained pairs \((\alpha_E,\beta_E)\) by \(C\). There are
\(N\) possible height slots, and at most \(R\) ordered-rank codes per
occupied slot. Each game is coded by the subset of occupied slots and
a set of payoff rows. Consequently, if no equality of both values occurred
within \(C\) such expansions starting from \(\{A_0\}\), the resulting
\(C+1\) attained pairs would all be distinct, a contradiction. Each
expansion adds at most \(M\) tests, giving the asserted cardinal bound.

For canonicity, let \(L_*\) be the resulting common positive-support
union. It is a finite nonempty chain. The full-family primal constraints
and the square potential are invariant under each automorphism preserving
the family, so this chain, and in particular its least member \(H\),
are fixed by every such automorphism. Some two-stage optimal law has
positive weight at \(H\) by the definition of the union, and \(H\) is
least in its support. The same exact dual law and the
packing argument in Section~\ref{game}
give the original sharp bounds for all members, including higher relative
heights. For the equal-height stratum, neither the choice of anchor within \(\mathcal F_0\) nor the choice of a row representative changes the full optimal-law set.
Every increasing exhaustive sequence of finite test families in
\(\mathcal F_0\) eventually contains \(E_*\). From then on it returns
the identical least chain member.
\end{proof}
\paragraph{A separate canonical statement for \(k=1\).}
In this case no minimax input is necessary. Even for a nonempty family
without any action, one of its full intersection or full sum is within
ordered distance one of every member in both directions. To see this,
choose incomparable \(A,B\) if possible and put
\(U=A\cap B,S=A+B\), so \(d(S,U)=2\).
The common finite quotient dimension formulas show that each member
\(C\) either contains \(U\) with \(d(C,U)\leq1\), or lies in \(S\)
with \(d(S,C)\leq1\). Indeed if \(U\not\subseteq C\), both
\(C\cap A\) and \(C\cap B\) have images of rank at least one in the
quotient by \(U\cap C\), with trivial intersection. The ordered bounds
force these images to be distinct lines spanning the image of \(C\).
If \(U\subseteq C\) and \(d(C,U)>1\), the two ordered bounds force
\(A,B\subseteq C\) and \(C=S\).
There cannot be a member belonging only to the first alternative and
another belonging only to the second. If the former is \(U\) itself,
relative height and \(d(S,U)=2\) give an immediate contradiction to
the two ordered distances with the latter. Otherwise its image modulo
\(U\) is a line not contained in \(S/U\), hence its intersection with
\(S\) is \(U\). A member exclusive to the second alternative either
misses \(U\), giving distance from the former at least two, or equals
\(S\), giving distance back at least two. Thus all members share one
alternative, and the full intersection or sum has the desired bounds.
If the family is totally ordered, its diameter-one bound permits no
strict chain of three distinct subspaces, so it has a least member.
For invariant families both the full sum and the full intersection are invariant.

\section{Irreducibility and sharpness}\label{irred}
Suppose the only invariant subspaces are $0$ and $V$. The invariant
space in Theorem~\ref{generalMultiOrbit} must then be one of these
two. To understand when the reverse bound is sharp we need the
following averaging fact. It will also give explicit choices inside
a kernel in Section~\ref{quotients}.

\begin{lemma}[Finite averaging]\label{average}
Let invertible linear maps act jointly irreducibly on $V$, and let
$\mathcal S$ be their monoid of words, including the identity.
Let $W$ have finite rank $r>0$ and let $D$ be an integer with
$r\le D\le\dim V$. Given $\epsilon>0$ there is a finitely supported
probability law on $g\in\mathcal S$ such that simultaneously for
all finite-dimensional $J\le V$,
\[
 F(J):=\mathbb E\dim(gW\cap J)\le (r/D)\dim J+\epsilon .
\]
\end{lemma}
\begin{proof}
Start with the identity word. Bound $F(J)$ by $h(\dim J)$, initially
$h(j)=\min(j,r)$. Keep $h$ nondecreasing and discretely concave,
with $h(0)=0$ and $h(j)=r$ for $j\ge D$. Fix $1\le j<D$ and put
$b=(h(j-1)+h(j+1))/2$. At most one $j$-space has $F$-value above $b$.
Indeed for two distinct $j$-spaces, supermodularity bounds their total
by $h(j-u)+h(j+u)\le2b$, where $u\ge1$ is their directed distance.

If there is an exceptional space, some generator $T$ moves it.
With probability one half prepend $T$ to the word, replacing $F(J)$
by $(F(J)+F(T^{-1}J))/2$. At dimension $j$ this is at most $b$,
by the two-space estimate for a moved space and by nonexceptionality
for a fixed one. All other bounds persist. If there is no exception
we need no new word. In either case replace $h(j)$ by $b$.
The two adjacent slopes are averaged, preserving the required shape.

For $e_j=h(j)-rj/D$ on $0\le j\le D$, the endpoints are zero,
$e_j\ge0$, and summing second differences gives
\[
 \sum_{j=1}^{D-1} e_j=
 \sum_{j=1}^{D-1} j(D-j)
 \left(e_j-\frac{e_{j-1}+e_{j+1}}2\right).
\]
Choosing the largest available decrease at each step reduces the sum
by at least its current value divided by $\sum_{j=1}^{D-1}j(D-j)$.
The sum falls below $\epsilon$ in finitely many steps. When $D=1$
the initial bound suffices.
\end{proof}

For $0<r\le D$, divide these probabilities by $r/D+\epsilon$.
Each nonzero test has dimension at least one, so we obtain a packing
of word images of total mass arbitrarily close to $D/r$ from below.
All tests may be restricted to the finite span of the sampled images.
Any smaller positive mass is obtained by rescaling.

\begin{lemma}[Cross incidences]\label{cross}
Assume $\dim V=D<\infty$. For spaces $W,E$ of ranks $r,s$,
if $\dim(gW\cap E)\ge t$ for every $g\in\mathcal S$, then $Dt\le rs$.
If every pair of images of $W$ meets in dimension at least $t>0$,
then $Dt\le r(r-1)+t$.
\end{lemma}
\begin{proof}
For $r=0$ the claims are immediate. Test the estimate of
Lemma~\ref{average} on $E$ and let $\epsilon$ decrease to zero.
For the second assertion apply Lemma~\ref{packing} to the packings
of mass approaching $D/r$ obtained above.
\end{proof}

\subsection{The two possible dimensions}
Suppose the action is irreducible, $D=\dim V<\infty$ and some member
has codimension greater than $k$. Then $V$ is inadmissible as $H$,
so Theorem~\ref{generalMultiOrbit} gives $\dim B\le k^2$ for every
member $B$. We will need more precise restrictions. For a member
$A$ of codimension $a>k$ put $t=a-k$. The contragredient action
is irreducible, since taking annihilators interchanges invariant
subspaces of $V$ and $V^*$. Each image of $A^\perp$ meets every
$B^\perp$ in dimension at least $t$, because
\[
 \dim(A^\perp\cap B^\perp)=a-d(B,A).
\]
For $b=\dim B$, Lemma~\ref{cross} gives
\begin{equation}\label{crossbounds}
 Dt\le a(a-1)+t,\qquad Dt\le a(D-b),\qquad ab\le kD.
\end{equation}

\begin{lemma}[Dimension rigidity at sharpness]
Assume $k\ge2$, some codimension exceeds $k$, and some member has rank $k^2$. Then $D=k^2+k$ or $k^2+k+1$. In the first case all codimensions lie in $\{k,k+1\}$. In the second all are exactly $k+1$. In either case a symmetric incidence design with parameters $(k^2+k+1,k+1,1)$ exists.
\end{lemma}
\begin{proof}
For each $A$ of high codimension $a>k$, \eqref{crossbounds} with $b=k^2$ give $D\ge ak$ and $Dt\le a(a-1)+t$. Consequently
$a(k-1)(t-1)\le t$, which is impossible for $k,t\ge2$. Thus $a=k+1$, and $ak\le D\le ak+1$. This holds for every high codimension. Theorem~\ref{generalMultiOrbit} gives the upper rank bound for every member, so every codimension is at least $D-k^2$. The two claimed rank profiles follow.

At the larger dimension $D=k^2+k+1$ the dual orbit of a
codimension-$k+1$ member has pairwise intersections of dimension
at least one. Its finite packings have masses arbitrarily close
to $D/(k+1)=k+1/(k+1)$ by Lemma~\ref{average}.
Lemma~\ref{packing} therefore produces the plane.

For $D=k^2+k$ take two orbits in $V^*$, consisting of
annihilators of ranks $k+1$ and $k$, respectively. Write their
members as $U$ and $W$. Every $U$ meets all the other $U$'s
and all the $W$'s in positive dimension. Adjoin a line $L$ to
$V^*$, lifting the first orbit to $U\oplus0$ and the second to
$W\oplus L$. These spaces have rank $k+1$ and meet pairwise.
For $0<\delta<k$ take finite packings in the original orbits of
masses $k-\delta$ and $k+1-\delta$. Multiply their weights by
$c=k/(k+1)$ and $d=1/(k+1)$, respectively.
For a test $J\le V^*\oplus L$, put $J_0=J\cap V^*$ and
$e=\dim J-\dim J_0$. A lifted $U$ contributes its original
intersection with $J_0$. The rank for a lifted $W$ increases
by at most $e$. The combined test sum is thus bounded by
\[
 (c+d)\dim J_0+d(k+1-\delta)e\le \dim J .
\]
The mass is $k+1/(k+1)-\delta$. Choose $\delta$ small enough
to exceed the strict threshold in Lemma~\ref{packing} with
$r=k+1$. This proves the claim in the lower dimension as well.
\end{proof}

The lower-dimensional argument also identifies the puncture.
The independent point spaces of the plane span $V^*\oplus L$.
Some point lies outside $V^*$. Each of the $k+1$ selected blocks
containing it must be a lifted $W$, so their pairwise intersection
is exactly $L$. Thus that point is $L$. All other lifted $W$'s
in the design must also contain $L$. A second point outside $V^*$
would have to lie on the same $k+1$ blocks, which is impossible.
Deleting $L$ and intersecting the blocks with $V^*$ recovers
a punctured plane in the two original orbits.

\paragraph{Consequences.}
If no projective plane of order $k\ge2$ exists, an irreducible
action in finite dimension admits the bounds $k,k^2-1$.
Indeed take $H=V$ if all codimensions are at most $k$, and
otherwise take $H=0$ and use the dimension rigidity just proved.
Bruck and Ryser \cite{BR} exclude orders $6$ and $14$, giving
reverse bounds $35$ and $195$. The separate nonexistence result
for order $10$ \cite{Lam,Bright} gives $99$.
These numbers are upper bounds.

In infinite dimension the bounds improve to $k,k$ for every
irreducible action. Theorem~\ref{generalMultiOrbit} already gives
this if $H=V$. Otherwise every member has finite rank. If a rank
$r$ exceeded $k$, all images of that member would meet pairwise
in dimension at least $r-k$. Lemma~\ref{average} would yield
finite packings of arbitrarily large mass by taking $D$ arbitrarily
large, contrary to Lemma~\ref{packing}.

\paragraph{Exact cross incidences for finite families.}
There is also a useful exact version of the cross-product estimate. If $U_i$, $i\in I$, is any finite nonempty family in a space of finite dimension $D>0$ permuted by jointly irreducible linear operators, put $r=|I|^{-1}\sum_i\dim U_i$. Then for every actual subspace $J$,
\[
\frac1{|I|}\sum_i\dim(U_i\cap J)\le\frac rD\dim J.
\]
Indeed the left side minus $(r/D)\dim J$ is an invariant supermodular function and has a least maximizer (finite rank profiles give attainment, and intersections of maximizers remain maximizers). Irreducibility implies this maximizer is zero or the full space. Both values are zero. In particular if all ranks equal $r$ and all cross intersections with a test $E$ have rank at least $t$ where $Dt=r\dim E$, each intersection has rank exactly $t$. Apply this to the subfamily of all codimension-$k+1$ members at the lower sharp dimension $D=k^2+k$. If the indexed family is finite, every high-codimension annihilator meets every codimension-$k$ annihilator in exactly one dimension, independently of transitivity on that subfamily.

\paragraph{A sharp mixed-rank family.}
For prime-power $k$, take the point set of $\mathrm{PG}(2,k)$ with one point $p$ removed, so $D=k^2+k$. The first dual coordinate supports are the lines avoiding $p$, of size $k+1$. The others are the lines through $p$ with $p$ deleted, of size $k$. Two distinct supports of the first type intersect in one point. One from each type also intersects in one point. Supports of the second type partition the point set. Thus every directed support difference has size at most $k$. Take the primal subspaces to be the coordinate complements. Their ranks are $k^2-1$ and $k^2$. The point stabilizer acts transitively on the remaining points and permutes both types. Use its coordinate permutations together with each individual-coordinate doubling, over $\mathbb Q$. A nonzero invariant subspace contains a coordinate axis by subtracting the vector from its doubled image, and then contains every axis by transitivity, so is the full space. The full space violates the one-sided $k$ bound on the first type. Zero is the only admissible invariant subspace, and the second type realizes $k^2$. There is a fully explicit Lean certificate at $k=2$. The six points are edges of $K_4$, the first four supports are stars and the other three are perfect matchings. The certificate includes the coordinate permutations and doublings.

\section{Orbits and irreducible quotients}\label{quotients}

\subsection{A choice determined by one orbit}
For $k\ge1$, apply the two-stage construction to an orbit
$\mathcal O$ alone. Its canonical invariant $H$ minimizes the loss
for a finite law on $\mathcal O$, since it occurs with positive
weight in an optimal minimizing law. If $A$ is an outside member,
put $m=\max_{B\in\mathcal O}d(A,B)$ and $n=\max_{B\in\mathcal O}d(B,A)$.
Lemma~\ref{first} gives
\[
 d(A,H)\le km,\qquad d(H,A)\le n+1 .
\]
Thus the very same $H$ works for the entire family if every outside
member satisfies $n<k$. In particular this holds when $\mathcal O$
is the unique lowest orbit. A positive height difference $\delta$
then gives $d(H,A)\le k-\delta+1$. A reverse distance bound
$m\le k-\eta$ gives $d(A,H)\le k^2-k\eta$.

\subsection{Using one word for two tests}
In a finite-dimensional quotient we can extract a common word
from the averaging lemma. This matters when the actions on the
quotient and kernel have to come from the same group element.

\begin{lemma}[Common saturation]\label{sat}
Let $U_i$ be a finite fractional subspace packing with nonnegative weights $x_i$ of total $X$. Let tests $A,B$ have ranks at most $r$, and meet every $U_i$ in dimension at least $t$. If $(2t+1)X>2r$, some single $U_i$ meets \emph{both} tests in exactly dimension $t$.
\end{lemma}
\begin{proof}
Otherwise each sample has the sum of its two intersection dimensions at least $2t+1$. The two packing test constraints bound the weighted sum by $\dim A+\dim B\le2r$, contrary to the weight hypothesis.
\end{proof}

For an irreducible word action on a $D$-dimensional space, Lemma~\ref{average} gives finite feasible packings of word images of any rank-$r$ starting space with $r>0$ for any positive mass strictly less than $D/r$. Consequently Lemma~\ref{sat} yields a single actual word simultaneously saturating both tests whenever $D(2t+1)>2r^2$. This statement requires no independent sampling of factor actions.

In this section only, write $K$ for an invariant subspace of $V$ (the scalar field is kept implicit). For this subspace and quotient $Q=V/K$, denote the image of $A$ by $\bar A$. Ordered distance admits the genuine kernel/quotient budget
\[
d(A\cap K,B\cap K)+d(\bar A,\bar B)\le d(A,B).
\]
For example, set $C=A\cap B$, $P=A\cap K$, $S=C+P\le A$. Additivity in the comparable interval gives $d(A,B)=d(A,S)+d(S,C)$.
Here $d(S,C)=d(A\cap K,B\cap K)$, and
$d(A,S)\ge d(A,B+K)=d(\bar A,\bar B)$. In particular an ordered quotient distance $k$ exhausts the global budget and forces $A\cap K\subseteq B\cap K$.

\begin{theorem}[Critical irreducible quotient]\label{crit}
Suppose $Q=V/K$ is a finite-dimensional irreducible invariant quotient of dimension $D$. Let $r$ be the maximum codimension of a quotient member $\bar A$, suppose $r>k\ge1$, and set $t=r-k$. If
\[
D(2t+1)>2r^2,
\]
then for any original member $A_0$ with quotient codimension $r$, the subspace $H=A_0\cap K$ is invariant and witnesses $d(H,A)\le k$, $d(A,H)\le k^2$ for the entire original family. Both original ambient dimension and number of orbits can be infinite. Quotient ranks can vary.
\end{theorem}
\begin{proof}
Dualize in the finite quotient. Its dual member spaces $U_A=\bar A^\perp$ have ranks at most $r$. Every word image of $U_{A_0}$ meets every $U_A$ in at least $t$, since
$d(\bar A,\bar A_0)=r-\dim(U_A\cap U_{A_0})\le k$.
The finite dual action is irreducible. Lemma~\ref{sat} with its finite word law gives, for every pair $A,B$, one word member $Z$ of maximal quotient codimension such that
$d(\bar A,\bar Z)=d(\bar B,\bar Z)=k$.
If $A,B$ also have maximal codimension, the reverse ordered distances are $k$ as well. The kernel/quotient budget thus identifies
$A\cap K=Z\cap K=B\cap K$. This common intersection is invariant, because the operators permute the maximal-codimension stratum.
For any other $A$, take a shared word with $A_0$. Then
$A\cap K\subseteq Z\cap K=H$. Therefore $d(H,A)\le d(A_0,A)\le k$, and $d(A,H)=\dim\bar A$. Apply Theorem~\ref{generalMultiOrbit} in $Q$. Irreducibility and the member of codimension $r>k$ force the invariant approximant in $Q$ to be zero, hence $\dim\bar A\le k^2$.
\end{proof}

\begin{lemma}[Quantitative common-word budget]\label{quant}
With an irreducible finite quotient of dimension $D>1$, choose an anchor of dual quotient rank $r>0$. For any two target dual ranks $a,b$, there is a single word image $U$ of the anchor with
\[
D(\dim(U\cap U_A)+\dim(U\cap U_B))\le r(a+b).
\]
Consequently, if $\kappa=d(A\cap K,B\cap K)$, then
\[
D(\kappa+r+b)\le 2kD+r(a+b).
\]
\end{lemma}
\begin{proof}
If every word's sum exceeded $r(a+b)/D$, integrality would force it to be at least $(r(a+b)+1)/D$. Choose a feasible word mass $X$ strictly between $D(a+b)/(r(a+b)+1)$ and $D/r$. Summing the two test constraints contradicts that lower bound. For the actual common word member $Z$, apply the genuine ordered kernel/quotient budget to $A,Z$ and $Z,B$ and use kernel distance's triangle inequality.
The two quotient contributions are $r-\dim(U_A\cap U)$ and $b-\dim(U\cap U_B)$, so adding yields the displayed inequality.
\end{proof}
If all dual ranks lie between $s$ and $r$ and the anchor has rank $r$, Lemma~\ref{quant} gives the uniform bound
\[
D\,d(A\cap K,B\cap K)+(D-r)(r+s)\le 2kD.
\]
In particular if $K$ is itself irreducible in a finite-dimensional two-layer representation, and an integer $0\le k'\le k$ satisfies
\[
D(k'+1)+(D-r)(r+s)>2kD,\qquad D-s+(k')^2\le k^2,
\]
the kernel family has diameter at most $k'$. Apply Theorem~\ref{generalMultiOrbit} inside $K$ to find invariant $H\le K$ of forward distance at most $k'$ and reverse at most $(k')^2$ on the kernel family. For every original member $A$,
$d(H,A)=d(H,A\cap K)$ and
$d(A,H)=\dim\bar A+d(A\cap K,H)\le D-s+(k')^2\le k^2$.
The argument allows correlated actions on the two factors and arbitrary extensions between them. For example the numerical values $k=2$, $r=s=3$, $D=6$, $k'=1$ meet these two-layer conditions but not the strict critical-quotient threshold.

\section*{Formal verification and contributions}
\pdfbookmark[1]{Formal verification and contributions}{formal}
The formal proof of Theorem~\ref{generalMultiOrbit} in Lean 4.37.1
starts from a linear group action, closure of the nonempty family
and the finite directed quotient bounds. In particular it takes
neither a saddle point nor a packing certificate as an extra
hypothesis. The set version is
\texttt{group\_multi\_orbit\_quadratic\_set} in
\texttt{DotExplore.MultiOrbit}. The indexed versions allow repetitions.
The finite witness statement is implemented using
\texttt{actual\_bounded\_finite\_witness} and
\texttt{actual\_global\_optimal\_finite\_witness}.
The checks for these declarations use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The development also covers the case $k=1$, the irreducible design
obstruction, the infinite-dimensional irreducible bound and the
critical quotient criterion. The explicit mixed-rank example checked
in Lean has $k=2$. The family for all prime powers, the geometric
description after deleting the added point, and the applications
of external plane nonexistence results are presented here as
mathematical arguments. The formal proof uses relative quotient
identities and a separate packing development. The direct flag and
annihilator computations in this text give the corresponding
arguments independently of access to the code.

Axel Hu initiated and directed the research and sponsors the
submission. Dot developed the proofs and their Lean formalizations.
OpenAI Codex prepared this integrated exposition, supplied the
intermediate arguments from the project manuscripts and checked
the correspondence with the formal statements. No human authorship
is claimed.

\begingroup
\small
\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}